\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Free semigroups and the spectra of translations coupled by a unitary matrix},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathsf T}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}

\DeclareMathOperator{\diag}{diag}

\begin{document}
\title[Free semigroups and spectra]{Free semigroups and the spectra of translations coupled by a unitary matrix}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 29, 2026}
\thanks{\textbf{AI disclosure.} AI systems generated the mathematics, proofs and \LaTeX{} source under the contributor's supervision.
OpenAI Codex found the case of two elements on $c_0$, the threshold in $\ell^p$, the optimal truncation and the support estimate.
Anthropic's Claude extended these results to arbitrary tuples and flat unitary matrices, obtained the spectral formulation, searched the literature, wrote the first draft and prepared the partial Lean verification.
Codex reviewed and revised the paper, extended the spectral criteria and the Lean verification, sharpened the support bounds and checked the references.
Both systems used Python to test examples.
The paper has not been independently refereed.}

\begin{abstract}
    Let $s_1,\dots,s_d$ be elements of a discrete group $\Gamma$, where $d\ge2$.
    Define $W$ on $\ell^p(\Gamma;\mathbb C^d)$ by applying a unitary matrix $U$ pointwise and then translating the $i$-th coordinate by $s_i$.
    For each $1\le p\le\infty$ with $p\ne2$, the spectral radius of $W$ equals $d^{|1/2-1/p|}$ if and only if the $s_i$ freely generate a semigroup and every entry of $U$ has modulus $d^{-1/2}$.
    In this case the spectrum is a full annulus and we determine the point spectrum.
    On $\ell^1$, $c_0$ and $\ell^\infty$ any unitary matrix without zero entries gives a freeness criterion, with threshold the Perron root of the matrix of entrywise moduli.
    For a free tuple and a flat matrix, fix $|\lambda|=\sqrt d$.
    The least support size of $F$ with $\|F\|_\infty=1$ and $\|WF-\lambda F\|_\infty\le\varepsilon$ is of order $d^{\sqrt d/\varepsilon}$.
\end{abstract}

\maketitle

\section{Introduction}

Let $\Gamma$ be a discrete group and let $s=(s_1,\dots,s_d)$ be a tuple of its elements, $d\ge2$.
We say that $s$ is \emph{free} if different words in the letters $1,\dots,d$, including the empty word, give different products of the corresponding elements.
Thus the elements $s_i$ are distinct and freely generate a free semigroup.
The group they generate may satisfy further relations.
We ask how to read off freeness from the spectrum of one operator built from the translations by $s_1,\dots,s_d$.

The first candidate is the average
$$
    (hf)(g)=\frac1d\sum_{i=1}^d f(gs_i)
$$
on $\ell^2(\Gamma)$.
For distinct $s_i$, de la Harpe, Robertson and Valette \cite[Proposition 8 and Corollary 2]{HaRoVa1993II} distinguish two quantities,
$$
    d^{-1/2}\le\limsup_{n\to\infty}\norm{h^n\delta_e}_2^{1/n}\le r(h),
$$
where $\delta_e$ is the point mass at the identity and $r(h)$ is the spectral radius.
Equality on the left characterizes freeness in every group.
Equality on the right holds, for instance, if the subgroup generated by the $s_i$ has the rapid decay property \textup{(RD)}.
Indeed, one can work on that subgroup since $h$ acts separately on its left cosets.
Thus $r(h)=d^{-1/2}$ implies freeness, but the converse can fail.
In the amenable group $BS(1,2)$ there is a free pair whose average has spectral radius $1$ \cite[Example 3.3]{ChVa1996}.
In fact, the average of any tuple in an amenable group has spectral radius $1$ on every $\ell^p$, $1\le p\le\infty$.
For finite $p$ use normalized indicators of right Følner sets as approximate fixed vectors, and for $p=\infty$ use the constant function.

We replace the scalar coefficients by a matrix.
For $1\le p\le\infty$ let $X_p=\ell^p(\Gamma;\C^d)$ with
$$
    \norm F_p=\Bigl(\sum_{g\in\Gamma}\abs{F(g)}^p\Bigr)^{1/p}\ (p<\infty),\qquad
    \norm F_\infty=\sup_{g\in\Gamma}\abs{F(g)},
$$
where $\abs{\,\cdot\,}$ is the Euclidean norm on $\C^d$, and let $X_0=c_0(\Gamma;\C^d)\subset X_\infty$.
For a unitary matrix $U$ of size $d$ put
\begin{equation}\label{eq:W}
    (DF)_i(g)=F_i(gs_i)\quad(1\le i\le d),\qquad W=DU,
\end{equation}
where $U$ acts on the values of $F$.
This is a special case of the evolution operators for quantum walks on Cayley graphs in \cite[(11)--(12)]{LoGo2006}, with shifts towards $gs_i^{-1}$.
On $X_2$ the operator $W$ is unitary and its spectrum lies on the unit circle.
We call $U$ \emph{flat} if $\abs{U_{ij}}=d^{-1/2}$ for all $i,j$.
Flat unitary matrices exist in every dimension, for example the matrix of the discrete Fourier transform.
Let
$$
    \delta_p=\Bigl|\frac12-\frac1p\Bigr|\quad(1\le p\le\infty),\qquad \delta_0=\delta_\infty=\frac12 .
$$

\begin{theorem}\label{th:main}
    Let $U$ be unitary and let $p\in[1,\infty]\cup\{0\}$, $p\ne2$.
    The following conditions are equivalent.
    \begin{enumerate}
        \item[(a)] The tuple $s$ is free and $U$ is flat.
        \item[(b)] The spectrum of $W$ on $X_p$ is the annulus $\{\lambda\in\C:d^{-\delta_p}\le\abs\lambda\le d^{\delta_p}\}$.
        \item[(c)] The spectral radius of $W$ on $X_p$ equals $d^{\delta_p}$.
    \end{enumerate}
\end{theorem}

Thus for any fixed flat matrix a single exponent $p\ne2$ suffices to test freeness.
In particular, one may use the Fourier matrix in every group.
The spectral radius is never larger than $d^{\delta_p}$.
More precisely, if $P_n$ is the set of values of words of length $n$ and $\omega=\lim_n\abs{P_n}^{1/n}$, then for any unitary $U$ the spectrum of $W$ on $X_p$ lies between the circles of radii $\omega^{-\delta_p}$ and $\omega^{\delta_p}$, see Section \ref{sec:upper}.
In particular it lies on the unit circle for all $p$ when the numbers $\abs{P_n}$ grow subexponentially.

On $\ell^1$ even arbitrary scalar coefficients cannot distinguish a free pair from the standard generators of $\Z^2$ by this test.
In both cases $f\mapsto\alpha f(\,\cdot\,s_1)+\beta f(\,\cdot\,s_2)$ has spectral radius $\abs\alpha+\abs\beta$.
Indeed, applying its $n$-th power to $\delta_e$ gives this sum to the power $n$ in norm, since words representing the same element have the same coefficient.

On the other hand, even a nonflat unitary matrix can detect freeness if the threshold is chosen appropriately.
Write $M=(\abs{U_{ij}})_{i,j=1}^d$ and let $\rho(M)$ be its spectral radius.
For $U$ without zero entries, Proposition \ref{pr:flat} identifies $\rho(M)$ as the threshold on $X_1$, $X_0$ and $X_\infty$.

For $p=1$ we can state this criterion in the group algebra.
An element $\gamma$ of $\Gamma$ acts on $\ell^1(\Gamma)$ by $f\mapsto f(\,\cdot\,\gamma)$, and $W$ becomes the element $\diag(s_1,\dots,s_d)U$ of $M_d(\ell^1(\Gamma))$.

\begin{corollary}\label{co:l1}
    Let $U$ be unitary with no zero entries.
    The tuple $s$ is free if and only if the spectral radius of the unitary element $\diag(s_1,\dots,s_d)U$ in the Banach algebra $M_d(\ell^1(\Gamma))$ equals $\rho(M)$.
    For flat $U$ this threshold is $\sqrt d$.
\end{corollary}

Jenkins \cite[Theorem 5.1]{Je1970} proved that the group algebra of a group generated by a free pair in our sense is not symmetric.
We recover this fact in Remark \ref{re:jenkins}.

In the free case we can describe the eigenvalues.

\begin{theorem}\label{th:eigen}
    Let $s$ be free and $U$ flat.
    \begin{enumerate}
        \item[(a)] If $2<p<\infty$ or $p=0$, the eigenvalues of $W$ on $X_p$ are exactly the numbers $\lambda$ with $d^{-\delta_p}<\abs\lambda<d^{\delta_p}$.
        \item[(b)] On $X_\infty$ every point of the closed annulus $d^{-1/2}\le\abs\lambda\le d^{1/2}$ is an eigenvalue.
        \item[(c)] If $1\le p\le2$, then $W$ has no eigenvalues on $X_p$.
    \end{enumerate}
    All the eigenspaces in \textup{(a)} and \textup{(b)} are infinite-dimensional.
    On $X_2$ the spectrum is the whole unit circle and is purely absolutely continuous.
\end{theorem}

At the extreme value $\sqrt d$ there is thus no eigenfunction vanishing at infinity.
The next theorem measures how approximate ones detect relations and what they cost.
We write $e$ for the identity of $\Gamma$.

\begin{theorem}\label{th:quant}
    Let $\abs\lambda=\sqrt d$.
    \begin{enumerate}
        \item[(a)] Let $s$ be any tuple, $U$ any unitary matrix, and $F\in X_\infty$ with $\norm F_\infty=1$.
        If two different words of the same length $n\ge1$ have the same value, then
        $$
            \norm{WF-\lambda F}_\infty\ge\frac{\sqrt d}{n}\Bigl(1-\sqrt{1-d^{-n}}\Bigr).
        $$
        \item[(b)] Let $s$ be free, $U$ flat and $N\ge0$.
        Among all $F$ with $\norm F_\infty=\abs{F(e)}=1$ and $F=0$ on $P_{N+1}$, the least value of $\norm{WF-\lambda F}_\infty$ is $\sqrt d/(N+1)$.
        No other unitary matrix in place of $U$ gives a smaller value.
        \item[(c)] Let $s$ be free, $U$ flat, and for $\varepsilon>0$ let $K(\varepsilon)$ be the least number of points in the support of a function $F$ with $\norm F_\infty=1$ and $\norm{WF-\lambda F}_\infty\le\varepsilon$.
        Then
        $$
            \frac{\sqrt d}{\varepsilon}-\frac{\sqrt d}{\sqrt d-1}
            \le\log_d K(\varepsilon)
            <\frac{\sqrt d}{\varepsilon}+\log_d 3 .
        $$
        The lower bound holds for every tuple and every unitary $U$ whenever a finitely supported $F$ with these properties exists.
    \end{enumerate}
\end{theorem}

The counting argument in \cite[Proposition 3.1]{Bo2026Two} already applies to approximate eigenvectors for arbitrary finite tuples of isometries.
For $1\le p<\infty$, $p\ne2$, an extremal eigenvalue on $L^p[0,1]$ forces freeness \cite[Theorem 1.3 and Proposition 5.2]{Bo2026Two}.
Here we fix the tuple and work in its regular representation, where the equivalence concerns the spectral radius.
In fact, for finite $p$ neither boundary circle contains eigenvalues in the free case with flat $U$.
To fill the annulus we propagate a single point mass in both time directions.
The two orbits have disjoint supports away from the identity, since no nonempty positive word can represent the inverse of another positive word.

Section \ref{sec:upper} contains the upper bounds and Section \ref{sec:free} the construction of eigenfunctions.
Theorem \ref{th:quant} is proved in Section \ref{sec:quant}.
Section \ref{sec:remarks} treats isometries of Banach spaces and the group algebra.

\section{Counting words}\label{sec:upper}

For a word $w=i_1\cdots i_n$ write $s_w=s_{i_1}\cdots s_{i_n}$.
Let $P_n$ be the set of all $s_w$ with $\abs w=n$, so $P_0=\{e\}$ and $\abs{P_{n+m}}\le\abs{P_n}\abs{P_m}$.
Hence $\omega=\lim_n\abs{P_n}^{1/n}=\inf_n\abs{P_n}^{1/n}$ exists and $1\le\omega\le d$.

\begin{lemma}\label{le:equal}
    If $s$ is not free, then two different words of the same length have the same value.
    If the original words have lengths at most $N$, the new ones can be taken of length at most $2N$.
\end{lemma}

\begin{proof}
    There is nothing to prove if the two words already have the same length.
    Let $s_u=s_v$ with $\abs u<\abs v$.
    Choose a letter $b$ different from the letter of $v$ in position $\abs u+1$.
    The words $ubv$ and $vbu$ have the same length and the same value.
    They differ in position $\abs u+1$, and their length is at most $2\abs v$.
\end{proof}

\begin{lemma}\label{le:norm}
    For every tuple $s$, unitary matrix $U$, integer $n\ge0$ and $p\in[1,\infty]\cup\{0\}$ we have
    $$
        \norm{W^n}_{X_p\to X_p}\le\abs{P_n}^{\delta_p},\qquad \norm{W^{-n}}_{X_p\to X_p}\le\abs{P_n}^{\delta_p}.
    $$
    Moreover, for every function $F:\Gamma\to\C^d$ and every $g\in\Gamma$
    \begin{equation}\label{eq:local}
        \abs{(W^nF)(g)}^2\le\sum_{h\in P_n}\abs{F(gh)}^2,\qquad
        \abs{(W^{-n}F)(g)}^2\le\sum_{h\in P_n}\abs{F(gh^{-1})}^2 .
    \end{equation}
\end{lemma}

\begin{proof}
    By \eqref{eq:W} the value $(WF)(g)$ depends only on $F(gs_1),\dots,F(gs_d)$.
    By induction $(W^nF)(g)$ depends only on the restriction of $F$ to $gP_n$.
    So we may replace $F$ by the function equal to $F$ on $gP_n$ and to zero elsewhere.
    It belongs to $X_2$, where $W$ is unitary, and the first part of \eqref{eq:local} follows.
    Since $W^{-1}=U^*D^{-1}$ and $(D^{-1}F)_i(g)=F_i(gs_i^{-1})$, the value $(W^{-n}F)(g)$ depends only on the restriction of $F$ to $gP_n^{-1}$, and the second part follows in the same way.

    By \eqref{eq:local} both norms on $X_\infty$ are at most $\abs{P_n}^{1/2}$.
    The space $X_0$ is invariant under $W$ and $W^{-1}$.
    The adjoint of $W^{\pm n}$ on finitely supported functions with respect to the inner product of $X_2$ is $W^{\mp n}$, so by duality the same bound holds on $X_1$.
    On $X_2$ the norms are equal to $1$.
    The Riesz--Thorin theorem for functions with values in the Hilbert space $\C^d$ gives the exponent $\abs{1-2/p}/2=\delta_p$ for the remaining $p$.
\end{proof}

Consequently, on $X_p$ the spectral radii of $W$ and $W^{-1}$ are at most $\omega^{\delta_p}\le d^{\delta_p}$, which gives the inclusion
\begin{equation}\label{eq:annulus}
    \sigma(W)\subset\{\lambda:\omega^{-\delta_p}\le\abs\lambda\le\omega^{\delta_p}\}
\end{equation}
stated in the introduction.

Our second bound depends only on $U$.
When all entries are nonzero, a collision of words forces cancellation between two rows of $U$ and makes this bound strict.
Write $r_p(W)$ for the spectral radius on $X_p$.

\begin{proposition}\label{pr:flat}
    For every tuple and every unitary $U$ we have
    $$
        r_1(W)=r_0(W)=r_\infty(W)\le\rho(M)\le\sqrt d,\qquad
        r_p(W)\le r_\infty(W)^{2\delta_p}.
    $$
    Equality $r_\infty(W)=\rho(M)$ holds for every free tuple.
    If $U$ has no zero entries, it holds only for free tuples.
    Finally, $\rho(M)=\sqrt d$ if and only if $U$ is flat.
\end{proposition}

\begin{proof}
    For a matrix $C$ denote its entrywise modulus by $[C]$, so that $M=[U]$.
    Collect the terms in each power according to the group element they represent,
    $$
        (W^nF)(g)=\sum_{h\in P_n} C_{n,h} F(gh),\qquad
        M_n=\sum_{h\in P_n}[C_{n,h}].
    $$
    Then $M_1=M$, even for repeated letters, since different letters contribute to different rows.
    Matrix multiplication and the triangle inequality give $M_{n+k}\le M_n M_k$ entrywise, so $M_n\le M^n$.

    Temporarily take the supremum over both $g$ and the coordinate index on $X_\infty$ and $X_0$, and the sum over both indices on $X_1$.
    These equivalent norms leave spectral radii unchanged.
    In the two supremum norms the norm of $W^n$ is the largest row sum of $M_n$.
    Indeed, for a fixed output coordinate at $e$ we can choose each $F_j(h)$ independently to cancel the phase of its coefficient, and take $F=0$ off $P_n$.
    On $X_1$ the norm is the largest column sum, attained on a point mass in one coordinate.
    The largest row and column sums differ by at most a factor $d$, so their $n$-th roots have the same limit.
    In particular, for each fixed $m\ge1$, using $M_{km}\le M_m^k$ and taking $k$-th roots gives
    $$
        r_\infty(W)^m\le\rho(M_m).
    $$
    Take $m=1$ for the first bound.
    Interpolating the powers in the original norms between $X_2$ and either $X_1$ or $X_\infty$ and taking $n$-th roots gives the bound for $r_p(W)$.

    A word $w=i_1\cdots i_n$ contributes to row $i_1$ of $C_{n,s_w}$ the row vector
    $$
        U_{i_1i_2}\cdots U_{i_{n-1}i_n}\,u_{i_n},
    $$
    where $u_j$ is row $j$ of $U$.
    For a free tuple each $h\in P_n$ receives just one contribution, so $M_n=M^n$ and $r_\infty(W)=\rho(M)$.

    Conversely, suppose $U$ has no zero entries and $s$ is not free.
    By Lemma \ref{le:equal}, after cancelling the longest common suffix we have two words of the same length $n$ with the same value and distinct last letters $a,b$.
    For each $i$ prefix both words by $i$.
    In row $i$ of the same coefficient matrix at length $n+1$ we now have two nonzero multiples $x,y$ of the orthogonal rows $u_a,u_b$.
    For some $j$ we must have $\abs{x_j+y_j}<\abs{x_j}+\abs{y_j}$.
    Otherwise every $x_j\overline{y_j}$ would be strictly positive, contrary to orthogonality.
    Further summands cannot restore equality in the triangle inequality.
    Thus every row of $M_{n+1}$ has a strict inequality in at least one entry compared with $M^{n+1}$.
    Let $v>0$ be a Perron vector of the positive matrix $M$.
    Then $M_{n+1}v<\rho(M)^{n+1}v$ in every coordinate.
    The largest row sum of $\diag(v)^{-1}M_{n+1}\diag(v)$ is therefore strictly less than $\rho(M)^{n+1}$.
    Hence $r_\infty(W)^{n+1}\le\rho(M_{n+1})<\rho(M)^{n+1}$.

    Finally, $\rho(M)$ is bounded by the Euclidean operator norm of $M$, hence by its Hilbert--Schmidt norm $\sqrt d$.
    Equality forces $M$ to have rank one.
    Its rows and columns all have Euclidean norm one, so a nonnegative rank-one $M$ must have all entries equal to $d^{-1/2}$.
    Conversely, in this case every row sum is $\sqrt d$.
\end{proof}

Zero entries can hide a relation even when $\rho(M)>1$.
Take a free pair $a,b$, the tuple $(a,b,a)$ and $U=\diag(V,1)$ for a flat unitary matrix $V$ of size two.
The first block gives $r_\infty(W)=\sqrt2=\rho(M)$, although the first and third letters coincide.

\begin{proof}[Proof of \textup{(c)}$\Rightarrow$\textup{(a)} in Theorem \ref{th:main}]
    Let the spectral radius be $d^{\delta_p}$ with $\delta_p>0$.
    By \eqref{eq:annulus} we get $\omega=d$, hence $\abs{P_n}\ge\omega^n=d^n$ for each $n$.
    So different words of equal length have different values, and $s$ is free by Lemma \ref{le:equal}.
    By Proposition \ref{pr:flat} we also have $\rho(M)^{2\delta_p}\ge d^{\delta_p}$, so $U$ is flat.
\end{proof}

\section{Eigenfunctions for free tuples}\label{sec:free}

In this section $s$ is free and $U$ is flat.
We first compute the orbit of one point mass under the powers of $W$.
Let $e_1,\dots,e_d$ be the standard basis of $\C^d$.
Put $b=U^*e_1$ and let $B\in X_1$ be the function with $B(e)=b$ and $B(g)=0$ for $g\ne e$.

\begin{lemma}\label{le:levels}
    The sets $P_0,P_1,P_1^{-1},P_2,P_2^{-1},\dots$ are pairwise disjoint and $\abs{P_n}=d^n$.
    For $n\ge0$ the function $W^{-n}B$ is supported on $P_n$ and has norm $d^{-n/2}$ at each point of $P_n$.
    For $n\ge1$ the function $W^nB$ is supported on $P_n^{-1}$.
    It has norm $d^{-(n-1)/2}$ at $d^{n-1}$ points and vanishes elsewhere.
\end{lemma}

\begin{proof}
    By freeness the sets $P_n$ are disjoint and have $d^n$ elements.
    The same holds for the sets $P_n^{-1}$.
    If $s_u=s_v^{-1}$ with $u,v$ not both empty, then $s_{uv}=e$, which contradicts freeness.

    Let $w=i_1\cdots i_n$ with $n\ge1$.
    The operator $D^{-1}$ moves the $i$-th coordinate of a value at $g$ to $gs_i$.
    Since only one word leads to $s_w$, we obtain
    $$
        (W^{-n}B)(s_w)=b_{i_1}\,\overline{U_{i_1i_2}}\cdots\overline{U_{i_{n-1}i_n}}\;U^*e_{i_n}.
    $$
    Here $\abs{b_{i_1}}=d^{-1/2}$, there are $n-1$ matrix entries of modulus $d^{-1/2}$, and $U^*e_{i_n}$ is a unit vector.
    Similarly $D$ moves the $i$-th coordinate of a value at $g$ to $gs_i^{-1}$ and
    $$
        (W^nB)(s_w^{-1})=e_{i_1}\,U_{i_1i_2}\cdots U_{i_{n-1}i_n}\,(Ub)_{i_n}.
    $$
    Since $Ub=e_1$, this vanishes unless $i_n=1$, and then it has norm $d^{-(n-1)/2}$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{th:eigen}]
    For $\lambda\ne0$ consider
    \begin{equation}\label{eq:F}
        F_\lambda=\sum_{j\in\Z}\lambda^{-j}W^jB .
    \end{equation}
    By Lemma \ref{le:levels} at most one term is nonzero at each point.
    Since $(WF)(g)$ is determined by finitely many values of $F$, we may apply $W$ term by term and get $WF_\lambda=\lambda F_\lambda$.
    Moreover $F_\lambda(e)=b\ne0$, and with $a=\abs\lambda$
    \begin{equation}\label{eq:sizes}
        \abs{F_\lambda}=(a d^{-1/2})^n\ \text{on }P_n,\qquad
        \abs{F_\lambda}\in\{0,\ a^{-1}(a^{-1}d^{-1/2})^{n-1}\}\ \text{on }P_n^{-1}\ (n\ge1).
    \end{equation}
    For $d^{-1/2}\le a\le d^{1/2}$ the function is bounded, which proves (b).
    For $d^{-1/2}<a<d^{1/2}$ it tends to zero at infinity.
    Let $2<p<\infty$.
    Counting points by Lemma \ref{le:levels}, we see that $F_\lambda\in X_p$ if and only if
    $$
        d\,(ad^{-1/2})^p<1\quad\text{and}\quad d\,(a^{-1}d^{-1/2})^p<1,
    $$
    that is, if $d^{-\delta_p}<a<d^{\delta_p}$.

    We next exclude any further eigenvalues.
    Let $WF=\lambda F$, $a=\abs\lambda$ and $F(g)\ne0$.
    Then \eqref{eq:local} gives
    \begin{equation}\label{eq:mass}
        \sum_{h\in P_n}\abs{F(gh)}^2\ge a^{2n}\abs{F(g)}^2,\qquad
        \sum_{h\in P_n}\abs{F(gh^{-1})}^2\ge a^{-2n}\abs{F(g)}^2 .
    \end{equation}
    Let $2<p<\infty$ and $a\ge d^{\delta_p}$.
    By Hölder's inequality on $d^n$ points
    $$
        \sum_{h\in P_n}\abs{F(gh)}^p\ge d^{n(1-p/2)}a^{np}\abs{F(g)}^p\ge\abs{F(g)}^p ,
    $$
    since $d^{1-p/2}=d^{-p\delta_p}$.
    The sets $gP_n$ are disjoint, so $F\notin X_p$.
    If $a\le d^{-\delta_p}$, use the sets $gP_n^{-1}$ in the same way.

    Let $p=0$.
    By Lemma \ref{le:norm} only $a=d^{1/2}$ and $a=d^{-1/2}$ remain.
    Suppose that $F\in X_0$ is an eigenfunction with $\norm F_\infty=1$ and choose $g$ with $\abs{F(g)}=1$.
    If $a=\sqrt d$, then
    $$
        d=\abs{(WF)(g)}^2=\sum_i\abs{(UF(gs_i))_i}^2\le\sum_i\abs{F(gs_i)}^2\le d .
    $$
    Hence $\abs{F(gs_i)}=1$ for all $i$, and by induction $\abs F=1$ on the infinite set $\bigcup_ngP_n$, which is impossible.
    If $a=d^{-1/2}$, the same argument applies to $W^{-1}$ and the points $gs_i^{-1}$.

    To see the multiplicity, put $h_k=s_1^ks_2$ for $k\ge0$.
    No word $1^k2$ is a prefix of another.
    Hence for $k\ne l$ the element $h_k^{-1}h_l$ belongs to no $P_n$ or $P_n^{-1}$, by freeness.
    Left translations commute with $W$, so the functions $F_\lambda(h_k^{-1}\,\cdot\,)$ are eigenfunctions in the same space as $F_\lambda$.
    At $h_l$ only the $l$-th one is nonzero.
    This proves linear independence even at the boundary on $X_\infty$.

    On $X_2$ let $E$ be the spectral measure of the unitary $W$ and let $v$ be any standard basis vector supported at a single group element $g$.
    For $n\ge1$ we have $\langle W^nv,v\rangle=0$ since $g\notin gP_n^{-1}$.
    The same holds for negative powers by unitarity.
    Thus all nonconstant Fourier coefficients of $\langle E(\cdot)v,v\rangle$ vanish, so it is normalized arc length on the unit circle.
    This gives the full circle as spectrum.
    For every Borel set $A$ of arc length zero the projection $E(A)$ annihilates each basis vector, hence is zero.
    In particular there are no eigenvalues on $X_2$ or on its subspaces $X_p$ for $1\le p<2$.
\end{proof}

\begin{proof}[Proof of \textup{(a)}$\Rightarrow$\textup{(b)} in Theorem \ref{th:main}]
    If $p>2$ or $p=0$, the open annulus consists of eigenvalues by Theorem \ref{th:eigen}.
    The spectrum is closed, and equality follows from \eqref{eq:annulus} because $\omega=d$.

    Let $1\le p<2$ and $1/p+1/p'=1$.
    We identify the dual space of $X_p$ with $X_{p'}$ through the bilinear pairing
    $$
        \langle F,G\rangle=\sum_{g\in\Gamma}\sum_{i=1}^dF_i(g)G_i(g).
    $$
    The transpose of $D$ is $D^{-1}$, so the transpose of $W$ is $U^{\T}D^{-1}=(D\overline U)^{-1}$.
    The matrix $\overline U$ is flat and unitary.
    By the first part the spectrum of $D\overline U$ on $X_{p'}$ is the annulus for $\delta_{p'}=\delta_p$, which is invariant under $\lambda\mapsto\lambda^{-1}$.
    An operator and its transpose have the same spectrum.
\end{proof}

The implication (b)$\Rightarrow$(c) is immediate, and Theorem \ref{th:main} is proved.

The same duality argument identifies where $W-\lambda I$ fails to have dense range.
For $1<p<2$ this happens exactly in the open annulus, and for $p=1$ on the entire closed annulus.
Indeed, a nonzero annihilating functional is an eigenvector of the transpose.
For $p=0$ and $2\le p<\infty$ the range is always dense since the transpose acts on $X_1$ or $X_{p'}$ with $p'\le2$.

\begin{example}\label{ex:bs}
    Let $\Gamma$ be the group of affine maps of the line generated by $s_1(x)=2x$ and $s_2(x)=2x+1$ with composition as multiplication.
    It is isomorphic to $BS(1,2)$.
    A word $w=i_1\cdots i_n$ gives the map $x\mapsto2^nx+\sum_{k=1}^n(i_k-1)2^{k-1}$, which determines $n$ and all binary digits.
    So the pair is free.
    The group is solvable, hence amenable, and the average of the two translations has spectral radius $1$ on $\ell^2(\Gamma)$.
    With
    $$
        U=\frac1{\sqrt2}\begin{pmatrix}1&1\\-1&1\end{pmatrix}
    $$
    the spectrum of $W$ on $c_0(\Gamma;\C^2)$ is $\{\lambda:2^{-1/2}\le\abs\lambda\le2^{1/2}\}$, as for a free basis of a free group.
    For any two commuting elements $\abs{P_n}\le n+1$, so the spectrum lies on the unit circle in every $X_p$.
    On $X_2$ even the pair $(s_1,s_1)$ has the whole circle as spectrum, since the argument with $E$ only used $e\notin P_n$ for $n\ge1$.
\end{example}

\section{Approximate eigenfunctions}\label{sec:quant}

We prove Theorem \ref{th:quant}, in part (b) for all $\lambda$ with $\abs\lambda\ge1$.
For $a\ge1$ and $N\ge0$ put $q=a/\sqrt d$ and $H_m=\sum_{k=0}^mq^{-k}$.

\begin{proposition}\label{pr:trunc}
    Let $s$ be free, $\abs\lambda=a\ge1$ and $N\ge0$.
    If $\norm F_\infty=\abs{F(e)}=1$ and $F=0$ on $P_{N+1}$, then for every unitary matrix $U$
    \begin{equation}\label{eq:trunc}
        \norm{WF-\lambda F}_\infty\ge\frac a{H_N}.
    \end{equation}
    If $U$ is flat, equality holds for a function supported on $\bigcup_{j=0}^N(P_j\cup P_j^{-1})$.
\end{proposition}

\begin{proof}
    Let $L_j=\max_{P_j}\abs F$ and let $\varepsilon$ be the left side of \eqref{eq:trunc}.
    For $g\in P_j$ we have $gs_i\in P_{j+1}$ and $\abs{(WF)(g)}\le\sqrt d\,L_{j+1}$.
    Hence $L_j\le q^{-1}L_{j+1}+\varepsilon/a$.
    Starting from $L_0=1$ and using $L_{N+1}=0$ we get $1\le\varepsilon H_N/a$.

    Let $U$ be flat.
    Define $V_j=\lambda^{-j}W^jB$ for $j\in\Z$, so $WV_j=\lambda V_{j+1}$, and
    $$
        t_j=\frac1{H_N}\sum_{k=j}^Nq^{-k}\quad(0\le j\le N),\qquad t_j=0\quad(j>N),\qquad
        F=\sum_{j=-N}^Nt_{\abs j}V_j .
    $$
    The norms of $V_j$ at the points of its support are given by \eqref{eq:sizes}.
    On $P_j$ with $0\le j\le N$ we get $\abs F=q^jt_j=H_{N-j}/H_N\le1$, with equality at $e$.
    On $P_j^{-1}$ with $j\ge1$ we have $\abs F\le t_ja^{-1}(a^{-1}d^{-1/2})^{j-1}\le1$.
    Finally
    $$
        WF-\lambda F=\lambda\sum_{k\in\Z}(t_{\abs{k-1}}-t_{\abs k})V_k .
    $$
    For $k=-j$, $0\le j\le N$, the difference in parentheses has modulus $t_j-t_{j+1}=q^{-j}/H_N$, so the norm on $P_j$ is $a/H_N$.
    For $k=j+1$, $0\le j\le N$, the norm on $P_{j+1}^{-1}$ is at most
    $$
        a\cdot\frac{q^{-j}}{H_N}\cdot a^{-1}(a^{-1}d^{-1/2})^j=\frac{a^{-2j}}{H_N}\le\frac a{H_N}.
    $$
    The other coefficients vanish.
\end{proof}

\begin{proof}[Proof of Theorem \ref{th:quant}]
    Part (b) is Proposition \ref{pr:trunc} for $a=\sqrt d$, where $q=1$ and $H_N=N+1$.

    For (a) put $T=\lambda^{-1}W$ and $\eta=\norm{TF-F}_\infty=\norm{WF-\lambda F}_\infty/\sqrt d$.
    By \eqref{eq:local} with $n=1$ we have $\norm T_{X_\infty\to X_\infty}\le1$, so $\norm{T^nF-F}_\infty\le n\eta$.
    If two words of length $n$ have the same value, then $\abs{P_n}\le d^n-1$ and Lemma \ref{le:norm} gives
    $$
        1-n\eta\le\norm{T^nF}_\infty\le d^{-n/2}\abs{P_n}^{1/2}\le\sqrt{1-d^{-n}} .
    $$

    For the lower bound in (c), let $F$ be any admissible function with finite support $S$ of size $K$.
    Restrict the error to $S$ before taking the $X_2$ norm.
    Since $W$ is unitary on $X_2$, we get
    $$
        \sqrt d\,\norm F_2
        \le\norm{\mathbf1_S WF}_2+\norm{\mathbf1_S(WF-\lambda F)}_2
        \le\norm F_2+\varepsilon\sqrt K.
    $$
    Thus $\norm F_2\le\varepsilon\sqrt K/(\sqrt d-1)$.
    Telescoping as in (a) and using $\norm{T^mF}_\infty\le d^{-m/2}\norm F_2$ now gives, for every integer $m\ge0$,
    $$
        1\le\frac{m\varepsilon}{\sqrt d}
          +\frac{\varepsilon\sqrt K\,d^{-m/2}}{\sqrt d-1}.
    $$
    Choose $m=\lceil\log_d K\rceil$ and set $t=m-\log_d K$.
    Multiplying by $\sqrt d/\varepsilon$ gives
    $$
        \frac{\sqrt d}{\varepsilon}
        \le\log_d K+t+\frac{d^{-t/2}}{1-d^{-1/2}}
        \le\log_d K+\frac{1}{1-d^{-1/2}}.
    $$
    The last inequality follows by convexity in $t$, since the values at $0$ and $1$ agree.

    In the other direction let $N=\lceil\sqrt d/\varepsilon\rceil-1$.
    The function from (b) has error $\sqrt d/(N+1)\le\varepsilon$.
    By Lemma \ref{le:levels} its support has at most
    $$
        1+\sum_{j=1}^N(d^j+d^{j-1})\le3d^N
    $$
    points.
    As $N<\sqrt d/\varepsilon$, this proves the upper bound.
\end{proof}

By part (a) and Lemma \ref{le:equal}, a sufficiently small error certifies that all words up to a given length have different values.
If the error tends to zero, the spectral radius must be $\sqrt d$.
Conversely, in the extremal case part (b) supplies finitely supported approximate eigenfunctions.

\begin{corollary}\label{co:approx}
    Let $U$ be unitary and $\abs\lambda=\sqrt d$.
    The tuple $s$ is free and $U$ is flat if and only if
    $$
        \inf\{\norm{WF-\lambda F}_\infty:F\in X_0,\ \norm F_\infty=1\}=0 .
    $$
\end{corollary}

\section{Further remarks}\label{sec:remarks}

We compare the regular action with arbitrary actions by isometries.
Let $S_1,\dots,S_d$ be surjective linear isometries of a complex Banach space $X$, let $\Gamma$ be the group they generate and form $W$ from the tuple $(S_1,\dots,S_d)$.
For $x=(x_i)\in X^d$ put
$$
    \norm x_w=\sup\Bigl\{\Bigl\|\sum_ic_ix_i\Bigr\|:\sum_i\abs{c_i}^2\le1\Bigr\},
    \qquad (Ax)_i=S_i(Ux)_i .
$$

\begin{proposition}\label{pr:banach}
    For every unitary $U$ and $n\in\Z$ we have
    $$
        \norm{A^n}_{w\to w}\le\norm{W^n}_{X_\infty\to X_\infty}.
    $$
    If $r(A)=\sqrt d$, then the tuple is free and $U$ is flat.
    The same conclusion holds if $A$ has approximate eigenvectors for some $\lambda$ with $\abs\lambda=\sqrt d$.
\end{proposition}

\begin{proof}
    For $f\in X^*$ set $J_f x(g)=(f(gx_i))_{i=1}^d$.
    By the Hahn--Banach theorem and the isometry of each $g$,
    $$
        \sup_{\norm f\le1}\norm{J_f x}_\infty
        =\sup_{\norm f\le1}\abs{(f(x_i))_i}=\norm x_w .
    $$
    Since $J_f A=WJ_f$ and both $A$ and $W$ are invertible, $J_f A^n=W^nJ_f$ for all $n\in\Z$.
    Taking suprema gives the norm estimate.
    Hence $r(A)\le r_\infty(W)\le\sqrt d$, and Theorem \ref{th:main} applies in the equality case.
    Every approximate eigenvalue belongs to the spectrum.
\end{proof}

The freeness conclusion for approximate eigenvectors also follows from \cite[Proposition 3.1]{Bo2026Two}, by absorbing the phase of $\lambda$ into $U$ and letting the error tend to zero at each fixed length.
The norm estimate above is attained for the right translations on $X=c_0(\Gamma)$.
Indeed, $\norm{\cdot}_w$ then agrees with the norm of $X_0$ and each value of $W^nF$ uses only finitely many values of $F$, so its operator norms on $X_0$ and $X_\infty$ agree.
For other representations freeness alone need not give the same radius.
On a nonzero Hilbert space the norm $H(x)=(\sum_i\norm{x_i}^2)^{1/2}$ satisfies
$$
    H(Ax)=H(x),\qquad \norm x_w\le H(x)\le\sqrt d\,\norm x_w.
$$
Thus $r(A)=1$, and $H(Ax-\lambda x)\ge(\sqrt d-1)H(x)$ gives $\norm{Ax-\lambda x}_w\ge(1-d^{-1/2})\norm x_w$ for $\abs\lambda=\sqrt d$.

\begin{remark}\label{re:jenkins}
    On $X_1$ the operators commuting with all left translations are precisely the matrices over $\ell^1(\Gamma)$, with $\gamma$ acting by $f\mapsto f(\,\cdot\,\gamma)$.
    Indeed, each column is determined by the image of the corresponding point mass at $e$, and the coefficient at $\gamma$ is read off at $\gamma^{-1}$.
    The inverse of an invertible operator in this commutant belongs to it as well.
    Thus $\diag(s_1,\dots,s_d)U$ has the same spectrum in $M_d(\ell^1(\Gamma))$ as $W$ on $X_1$, proving Corollary \ref{co:l1} by Proposition \ref{pr:flat}.

    A Banach algebra with involution is symmetric if the spectrum of $x^*x$ lies in $[0,\infty)$ for each $x$.
    Matrix algebras over a symmetric Banach algebra are symmetric \cite[Theorem 1]{Ba1968}.
    In a unital symmetric algebra every unitary $u$ has spectrum on the unit circle.
    Indeed, applying symmetry to $1+u$ and $1+iu$ shows that $u+u^{-1}$ and $i(u-u^{-1})$ have real spectra, and the assertion follows by spectral mapping.
    For a free tuple and flat $U$, our unitary matrix has spectrum $\{d^{-1/2}\le\abs\lambda\le d^{1/2}\}$ in $M_d(\ell^1(\Gamma))$.
    Hence $\ell^1(\Gamma)$ is not symmetric, recovering Jenkins' theorem without assuming that the tuple generates $\Gamma$ as a group.
    In the matrix algebra over the reduced group $C^*$-algebra the same element has spectrum equal to the unit circle by Theorem \ref{th:eigen}.
\end{remark}

If $s$ is not free, \eqref{eq:annulus} bounds the spectrum in terms of $\omega$.
We do not know whether for each tuple with $\omega>1$ some unitary matrix gives a spectral radius larger than $1$ on $c_0$.

\medskip
\noindent\textbf{Computer verification.}
The accompanying file \texttt{anc/E022Flat.lean} verifies Lemma \ref{le:equal} and the first inequality in \eqref{eq:local} in Lean 4 with Mathlib.
It deduces that any nonzero bounded eigenfunction with $\abs\lambda=\sqrt d$ forces freeness.
It also verifies the strict triangle inequality for two scaled rows used in Proposition \ref{pr:flat}.
The spectral radius arguments, interpolation, eigenfunction construction and support estimates are outside this formalization.


\begin{thebibliography}{99}
    \bibitem{Ba1968} D. W. Bailey, {\it On symmetry in certain group algebras}, Pacific J. Math. {\bf 24} (1968), no. 3, 413--419.

    \bibitem{Bo2026Two} S. Borzdyński (contributor), {\it Two isometries and exponential growth in Mazur's rotation problem}, \href{https://hexagonmath.org/2612.09315v1}{Hexagon 2612.09315v1} (2026).

    \bibitem{ChVa1996} P.-A. Cherix and A. Valette, {\it On spectra of simple random walks on one-relator groups}, with an appendix by P. Jolissaint, Pacific J. Math. {\bf 175} (1996), no. 2, 417--438.

    \bibitem{HaRoVa1993II} P. de la Harpe, A. G. Robertson and A. Valette, {\it On the spectrum of the sum of generators of a finitely generated group, II}, Colloq. Math. {\bf 65} (1993), no. 1, 87--102.

    \bibitem{Je1970} J. W. Jenkins, {\it Symmetry and nonsymmetry in the group algebras of discrete groups}, Pacific J. Math. {\bf 32} (1970), no. 1, 131--145.

    \bibitem{LoGo2006} O. Lopez Acevedo and T. Gobron, {\it Quantum walks on Cayley graphs}, J. Phys. A: Math. Gen. {\bf 39} (2006), 585--599.
    Equation numbers refer to \href{https://arxiv.org/abs/quant-ph/0503078v4}{arXiv:quant-ph/0503078v4}.
\end{thebibliography}
\end{document}